\documentclass[11pt, a4paper, english]{amsart}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage[T1]{fontenc}
\IfFileExists{BOONDOX-r-calo.tfm}{%
    \usepackage[cal=boondoxo,scr=euler]{mathalfa}%
}{%
    \usepackage{lmodern}
    \usepackage[scr=euler]{mathalfa}%
}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[linktocpage]{hyperref}
\usepackage{cleveref}
\DeclareMathAlphabet{\mathsf}{OT1}{\sfdefault}{m}{n}

\hypersetup{
    pdftitle = {The Neggers--Stanley conjecture for graded posets},
    colorlinks = true,
    linkbordercolor = {white},
    linkcolor = {NavyBlue},
    anchorcolor = {black},
    citecolor = {NavyBlue},
    filecolor = {cyan},
    menucolor = {NavyBlue},
    runcolor = {cyan},
    urlcolor = {NavyBlue}
}

\usepackage[margin=1.25in]{geometry}
\title[The Neggers--Stanley conjecture for graded posets]
{The Neggers--Stanley conjecture\\ for graded posets}
\thanks{\hspace*{-1.25em}J.~Neggers, \emph{J. Combin. Inform. System Sci.} \textbf{3} (1978), 113--133, p.~114.\newline
R.~P.~Stanley, \emph{Mathematics: Frontiers and Perspectives} (2000), 295--319, \href{https://math.mit.edu/~rstan/pubs/pubfiles/116.pdf\#page=23}{Problem~20}.\newline
P.~Br\"and\'en, \emph{Handbook of Enumerative Combinatorics} (2015), 437--483, p.~455, \href{https://doi.org/10.1201/b18255-13}{Question~7.6.4}.}

\begin{document}

\begin{abstract}
Counterexamples to the conjecture arise by taking the disjoint union of two maximally ranked posets, to which extra comparability relations are added (for special choices of $i$, all the elements of rank $i$ from one of the parts are declared to be smaller than all the elements of rank $i+1$ in the other part). For the $175$-element poset $P$ below, the Ehrhart $h^*$-polynomial of the order polytope of $P$,  $h(t)\coloneqq h^*(\mathcal O(P);t)$ is not real-rooted.
\end{abstract}

\maketitle

\def\A{1,1,1,1,1,1,2,2,2,2,2,2,2,2,2,2,2,2,2,2,2,2}
\def\B{10,10,10,10,10,10,11,12,1,1,1,12,1,1,1,19,1,1,1,12,1,1}
\def\crossings{6,7,8}

{\centering
\begin{tikzpicture}[x=1cm,y=.632cm,
    cover/.style={line width=.16pt,black!65},
    bridge/.style={line width=.28pt,NavyBlue!65!black}]
    \foreach \side/\centre in {A/-4.04,B/.97}{
        \edef\blocks{\csname\side\endcsname}
        \foreach \size [count=\level] in \blocks {
            \expandafter\xdef\csname size\side\level\endcsname{\size}
            \foreach \i in {1,...,\size}
                \coordinate (\side-\level-\i) at
                    ({\centre+(\i-(\size+1)/2)*(\size==2?.77:.40)},\level);
        }
    }

    \newcommand{\joinblocks}[4]{
        \pgfmathtruncatemacro{\nextlevel}{#3+1}
        \edef\lastlower{\csname size#1#3\endcsname}
        \edef\lastupper{\csname size#2\nextlevel\endcsname}
        \foreach \i in {1,...,\lastlower}
            \foreach \j in {1,...,\lastupper}
                \draw[#4] (#1-#3-\i) -- (#2-\nextlevel-\j);
    }
    \foreach \level in {1,...,21}{
        \joinblocks{A}{A}{\level}{cover}
        \joinblocks{B}{B}{\level}{cover}
    }
    \foreach \level in \crossings {\joinblocks{A}{B}{\level}{bridge}}

    \foreach \side in {A,B}{
        \edef\blocks{\csname\side\endcsname}
        \foreach \size [count=\level] in \blocks {
            \foreach \i in {1,...,\size}
                \fill (\side-\level-\i) circle[radius=1.55pt];
        }
    }
    \foreach \size [count=\level] in \B {
        \ifnum\size>2
            \node[anchor=west,inner sep=0pt,font=\scriptsize,black!84]
                at ([xshift=6pt]B-\level-\size) {$\size$};
        \fi
    }
\end{tikzpicture}
\par}
\bigskip
\noindent
By Laguerre's inequality, $h(t)\coloneqq h^*(\mathcal O(P);t)$ cannot be real-rooted, since
\[
    h'(-4600)^2 < h(-4600)\,h''(-4600).
\]

\end{document}